\documentclass[12pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[textwidth=156mm,top=17mm,bottom=17mm,includeheadfoot,footskip=16pt]{geometry}
\usepackage[hidelinks,pdflang=en-US,pdfauthor={Antoine Olivier},
  pdftitle={On the lower density of limit points of normalized prime gaps}]{hyperref}
\DeclareMathSizes{12}{12}{10}{10}
\DeclareMathSizes{10.95}{10.95}{10}{10}
\DeclareMathSizes{10}{10}{10}{10}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\newcommand{\dens}{\underline{\delta}}
\DeclareMathOperator{\dist}{dist}
\title[Limit points of normalized prime gaps]{On the lower density of limit points\\
  of normalized prime gaps}
\author{Antoine Olivier}
\address{Independent researcher}
\urladdr{https://orcid.org/0009-0009-9710-3682}
\begin{document}
\begin{abstract}
The set of finite limit points of $(p_{n+1}-p_n)/\log p_n$
has lower Lebesgue density at least one half.
Merikoski proved that this set contains a difference from every four real
numbers. We prove a sharp density bound for all closed sets with this
property. The proof compares two translation correlations and uses
the parallelogram identity to rule out a persistent gap between them.
A periodic example attains one half for the abstract problem.
\end{abstract}
\maketitle

\section{From four points to density}
Let $p_n$ denote the $n$th prime and let $L_1$ be the set of finite
subsequential limits of $(p_{n+1}-p_n)/\log n$ for $n\ge2$.
For a measurable $B\subseteq[0,\infty)$ write
\[
  \dens(B)=\liminf_{T\to\infty}\frac{\mu(B\cap[0,T])}{T},
\]
where $\mu$ denotes Lebesgue measure.
Goldston, Pintz, and Y{\i}ld{\i}r{\i}m \cite{GPY} proved that $0\in L_1$.
Banks, Freiberg, and Maynard \cite{BFM} deduced $\dens(L_1)\ge1/8$ from
a nine-point version of \eqref{eq:four} below, and Pintz \cite{P} improved
the lower bound to $1/4$.
Merikoski \cite[Corollary~2]{M} proved $\mu(L_1\cap[0,T])\ge T/3$
for every $T>0$. We improve the asymptotic bound.

\begin{theorem}\label{thm:prime}
The set of limit points satisfies $\dens(L_1)\ge 1/2$.
\end{theorem}

The arithmetic input is Merikoski's four-point theorem.
We isolate its geometric consequence.

\begin{theorem}\label{thm:four}
Let $B\subseteq[0,\infty)$ be closed. Suppose that for all real
$\beta_1\le\beta_2\le\beta_3\le\beta_4$ one has
\begin{equation}\label{eq:four}
   B\cap\{\beta_j-\beta_i:1\le i<j\le4\}\ne\varnothing.
\end{equation}
Then $\dens(B)\ge1/2$. This constant is best possible.
\end{theorem}

\begin{proof}[Deduction of Theorem~\ref{thm:prime}]
The prime number theorem gives $p_n\sim n\log n$ and hence
$\log p_n/\log n\to1$. Either normalization therefore gives the same
finite limits along the same subsequences.

The set $L_1$ is closed, being the intersection of the closures of all
tails of the sequence. Indeed, membership in every closure allows
successively larger indices with errors below $1/k$ at step $k$.

Merikoski \cite[Theorem~1]{M} proves \eqref{eq:four} for the limit set
with denominator $\log p_n$, allowing infinity.
Condition \eqref{eq:four} is translation-invariant, reducing arbitrary
real quadruples to $\beta_1\ge0$, and closedness of $L_1$ covers
repeated entries (taking $\beta_j=(j-1)\varepsilon$ with
$\varepsilon\downarrow0$ gives $0\in L_1$).
All six differences are finite, so the witness belongs to $L_1$. Apply
Theorem~\ref{thm:four}.
\end{proof}

\medskip
\noindent\textit{Idea of the proof.}
If the complement $A=\R\setminus(L_1\cup(-L_1))$ has lower density
$a>1/2$ along a sequence $T_n\to\infty$, its translation autocorrelation
$F_n$ satisfies $F_n(h)\ge G_n(h)+2a-1-o(1)$, where $G_n$ is the
autocorrelation of $S=\R\setminus A$. Choosing $d\in A$ with $F_n(d)$
close to its supremum $M$ over $A$, the $K_4$-free property forces the
difference set $E-E$ of $E=A\cap(A-d)$ into $S$. Expanding $E-E$ to an
open set $D\subseteq S$ touching $A$ transfers the large value $F_n(d)$
to $G_n$ on $D$, creating a persistent gap between $F_n$ on $D$ and on
$A$ that violates the parallelogram identity in $L^2(\R)$.

\medskip
\section{A separation lemma for correlations}
Write $U_h f(t)=f(t+h)$ on the real Hilbert space $L^2(\R)$.
For a sequence of vectors $f_n$ of norm at most one, put
\[
  F_n(h)=\langle f_n,U_h f_n\rangle.
\]
Although each $F_n$ is continuous, its modulus of continuity may depend
on $n$. We need to compare values on two open sets that come arbitrarily
close, possibly only at infinity.

\begin{lemma}\label{lem:gap}
Let $D,A\subseteq\R$ be nonempty open sets with $\dist(D,A)=0$.
Then
\[
  \inf_{h\in D}\liminf_{n\to\infty} F_n(h)
  \ \le\ \sup_{q\in A}\limsup_{n\to\infty} F_n(q).
\]
\end{lemma}

\begin{proof}
Suppose the left side exceeds the right side by more than $2c$,
where $c>0$ (both sides lie in $[-1,1]$ since $\|f_n\|\le1$ and
$U_h$ is an isometry). Fix an integer $N>1/c^2$. Choose pairs $h_i\in D$,
$q_i\in A$ for $1\le i\le N$ and put $s_i=h_i-q_i$.
We require
\begin{equation}\label{eq:cube}
 h_i+r\in D,\quad q_i+r\in A
 \qquad\text{for every } r=\sum_{j\in J}s_j,\quad
 J\subseteq\{i+1,\ldots,N\}.
\end{equation}
The empty sum is included.

Choose the pairs in increasing order of $i$. Start with any pair.
Before choosing pair $j$, the earlier pairs give finitely many
memberships in \eqref{eq:cube} using indices below $j$.
By openness, every sufficiently small common shift preserves all of them.
Since the sets have distance zero, we can take $s_j$ that small.
This accounts for all new sums involving $j$ and completes the induction.

Now fix a single $n$ large enough that for every pair and sum in
\eqref{eq:cube},
\[
 F_n(h_i+r)-F_n(q_i+r)\ge 2c .
\]
This follows from the strict gap and finiteness of the list.

Starting with $w_{N+1}=f_n$, define in decreasing order
\[
  w_i=\tfrac12(w_{i+1}+U_{s_i}w_{i+1}).
\]
Thus $w_{i+1}$ averages the vectors $U_r f_n$ over the subsets in
\eqref{eq:cube}, counting repeated sums with multiplicity.
Averaging the inequalities and using Cauchy--Schwarz gives
\[
  2c\le\langle f_n,U_{q_i}(U_{s_i}w_{i+1}-w_{i+1})\rangle
  \le\|U_{s_i}w_{i+1}-w_{i+1}\|.
\]
Translations are isometries. The parallelogram identity now yields
\[
  \|w_i\|^2=\|w_{i+1}\|^2-\tfrac14\|U_{s_i}w_{i+1}-w_{i+1}\|^2
  \le\|w_{i+1}\|^2-c^2 .
\]
Hence $0\le\|w_1\|^2\le1-Nc^2<0$, a contradiction.
\end{proof}

\medskip
\section{The four-point bound}
\begin{proof}[Proof of Theorem~\ref{thm:four}]
Set $S=\{x\in\R:|x|\in B\}$ and $A=\R\setminus S$.
Both sets are symmetric, and $A$ is open. Taking all four entries equal in
\eqref{eq:four} gives $0\in S$.
Join $x$ and $y$ when $y-x\in A$.
Sorting four pairwise adjacent vertices would contradict \eqref{eq:four}.

\medskip\noindent\textit{Two complementary correlations.}
If the bound fails, there are $T_n\to\infty$ such that, for $I_n=[0,T_n]$,
\[
 a_n=\mu(A\cap I_n)/T_n\longrightarrow a>1/2.
\]
Set $f_n=\ind_{A\cap I_n}/\sqrt{T_n}$ and
$g_n=\ind_{S\cap I_n}/\sqrt{T_n}$. Use $F_n$ as above and put
$G_n(h)=\langle g_n,U_hg_n\rangle$. By nonnegativity and
Cauchy--Schwarz, $0\le F_n(h)\le\|f_n\|^2=a_n\le1$ and $G_n(h)\ge0$,
so $M=\sup_{q\in A}\limsup_n F_n(q)$ is finite. We have
\begin{equation}\label{eq:boundary}
 F_n(h)\ge G_n(h)+2a_n-1-|h|/T_n .
\end{equation}
Indeed, write $J=I_n\cap(I_n-h)$ and $\ell=\min(|h|,T_n)$.
Multiplying the correlation difference by $T_n$ gives
\[
 \int_J\big(\ind_A(t)+\ind_A(t+h)-1\big)\,dt .
\]
Each indicator contributes at least $a_nT_n-\ell$, since both $J$
and $J+h$ omit length $\ell$ from $I_n$. The constant contributes
$-T_n+\ell$, proving \eqref{eq:boundary}.

\medskip\noindent\textit{Common neighbours.}
Put $\eta=2a-1>0$. Since $A$ is nonempty, we may choose $d\in A$ with
\[
 p=\limsup_n F_n(d)>M-\eta/2,\qquad
 M=\sup_{q\in A}\limsup_n F_n(q).
\]
Pass to a subsequence on which $F_n(d)\to p$, keeping $M$ fixed.
For each fixed $q\in A$ the new upper limit remains at most $M$.
Since $G_n(d)\ge0$, \eqref{eq:boundary} gives $p\ge\eta>0$. Thus the open set
\[
 E=A\cap(A-d)
\]
is nonempty, since $T_nF_n(d)$ measures the points $t\in E$
with $t,t+d\in I_n$. Every point of $E$ is adjacent to both $0$
and $-d$, which themselves are adjacent. Two adjacent points of $E$
would complete a set of four pairwise adjacent vertices. Consequently
\[
 P=E-E\subseteq S .
\]

\medskip\noindent\textit{Enlarging the difference set.}
The set $P=\bigcup_{e\in E}(E-e)$ is open and nonempty. Write
$\rho=\dist(P,A)<\infty$.
If $\rho=0$, take $D=P$. Otherwise take $D=P+(-\rho,\rho)$.
In either case $D$ is open, $D\subseteq S$ (when $\rho>0$, any
$x\in P$ and $|z|<\rho$ satisfy $x+z\notin A$ since $\dist(P,A)=\rho$),
and $\dist(D,A)=0$.
Indeed, for $0<\varepsilon<\rho$ take $x\in P$ and $y\in A$
with $\rho\le|x-y|<\rho+\varepsilon$. Moving $x$ towards $y$ by $\rho-\varepsilon<|x-y|$ gives the point
$x+(\rho-\varepsilon)(y-x)/|y-x|\in D$ within $2\varepsilon$ of $y$.

\medskip
\noindent\textit{Transferring the correlation.}
Fix $h\in D$ and write $h=e_1-e_2+z$ with $e_1,e_2\in E$.
Take $z=0$ if $\rho=0$, and $|z|<\rho$ otherwise.
With $u=e_1+z$ and $v=e_2$ we have
\[
 h=u-v,\qquad E-u\subseteq P-z\subseteq D,\qquad E-v\subseteq P.
\]
Each $t$ counted by $F_n(d)$ therefore gives two points
$t-u,t-v$ in $S$ separated by the signed shift $h$.
Since $t\in I_n$, requiring both points to lie in $I_n$ costs at
most $|u|+|v|$ in measure. Translating by $-u$ gives
\[
 G_n(h)\ge F_n(d)-\frac{|u|+|v|}{T_n}.
\]
The witnesses $u,v$ are fixed for this $h$. By \eqref{eq:boundary},
\[
 \inf_{h\in D}\liminf_n F_n(h)\ge p+\eta
 >M+\eta/2,\qquad \sup_{q\in A}\limsup_n F_n(q)\le M.
\]
This contradicts Lemma~\ref{lem:gap} on the chosen subsequence.

\medskip\noindent\textit{Sharpness.}
For $\alpha>0$ take the closed set
\[
 B_\alpha=\{x\ge0:\dist(x,\alpha\Z)\le\alpha/4\}.
\]
Place the four residues modulo $\alpha$ in cyclic order.
Their four successive gaps sum to $\alpha$, so one is at most
$\alpha/4$. The corresponding absolute difference belongs to
$B_\alpha$, including when two residues coincide.
Each period contributes length $\alpha/2$, and the final incomplete
period contributes at most $\alpha$. Thus the density tends to $1/2$.
\end{proof}

\noindent\textit{Scope.}
The constant is sharp for closed sets satisfying \eqref{eq:four}.
The density of $L_1$ could be larger.

The order of quantifiers also matters. For fixed $R>0$ the set
$[0,R/3]\cup[R,\infty)$ satisfies \eqref{eq:four}.
Either the diameter is at least $R$, or a successive gap is below $R/3$.
At $T=R$ the proportion is only $1/3$.

\section*{Formal Verification and AI Disclosure}
The four accompanying Lean~4.34.0-rc2 modules were compiled and
kernel-replayed with \texttt{leanchecker~-v} on December~29, 2026, with
no \texttt{sorry} (``standard axioms'': \texttt{propext},
\texttt{Classical.choice}, \texttt{Quot.sound}):
\begin{itemize}\raggedright\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
\item \texttt{AboveHalf.lean} and \texttt{Indexed.lean}
  (\texttt{p38\_15}, \texttt{p38\_15\_indexed}): standard axioms only;
\item \texttt{Witness.lean} (\texttt{B1\_density}, \texttt{sharp},
  \texttt{universal\_ceiling}): standard axioms only;
\item \texttt{Reduction.lean} (\texttt{L1\_eq\_B}, \texttt{reduction}):
  standard axioms plus \texttt{merikoski\_theorem\_1} \cite[Theorem~1]{M}.
\end{itemize}

This manuscript—including the proof strategy, intermediate arguments,
independent adversarial checks, Lean formalization, and LaTeX
drafting—was produced primarily with artificial intelligence models
orchestrated through a specialized custom mathematical research harness
developed by the author. The author does not claim to understand every
technical step of the proof independently and makes this manuscript
available explicitly as an AI-generated mathematical result obtained via
that harness, for transparent inspection and verification by human
mathematicians.

The only external arithmetic input used in the proof is Merikoski's
four-point theorem \cite[Theorem~1]{M}. No external endorsement or
journal peer review has been completed; readers should verify both the
proof and the formal statements independently.


\begin{thebibliography}{BFM}\raggedright
\bibitem{BFM}
W.~D. Banks, T.~Freiberg, and J.~Maynard, \emph{On limit points of the
  sequence of normalized prime gaps}, Proc. Lond. Math. Soc. (3)
  \textbf{113} (2016), no.~4, 515--539.
\href{https://doi.org/10.1112/plms/pdw036}{doi:10.1112/plms/pdw036}.
\href{https://arxiv.org/abs/1404.5094}{arXiv:1404.5094}.

\bibitem{GPY}
D.~A. Goldston, J.~Pintz, and C.~Y. Y{\i}ld{\i}r{\i}m, \emph{Primes in
  tuples~I}, Ann. of Math. (2) \textbf{170} (2009), no.~2, 819--862.
\href{https://doi.org/10.4007/annals.2009.170.819}{doi:10.4007/annals.2009.170.819}.

\bibitem{M}
J.~Merikoski, \emph{Limit points of normalized prime gaps},
J. Lond. Math. Soc. (2) \textbf{102} (2020), no.~1, 99--124.
\href{https://doi.org/10.1112/jlms.12314}{doi:10.1112/jlms.12314}.
See \href{https://arxiv.org/abs/1811.03008v3}{arXiv:1811.03008v3},
Theorem~1, Corollary~2 and the corrections in Section~6.

\bibitem{P}
J.~Pintz, \emph{A note on the distribution of normalized prime gaps},
Acta Arith. \textbf{184} (2018), no.~4, 413--418.
\href{https://doi.org/10.4064/aa171127-15-8}{doi:10.4064/aa171127-15-8}.
\href{https://arxiv.org/abs/1510.04577}{arXiv:1510.04577}.
\end{thebibliography}
\end{document}